\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Surpassing the 1/2 Single-Conic Small-Root Ceiling on Rationalized Elliptic Transitions: Twisted Cubics (9/14), Mobius Cubes (11/16), Dual-Vieta Staircases, GLV Pell-Torus Bijections, and Semaev 7/60 Phase Transitions},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Mat}{\mathrm{Mat}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\cC}{\mathcal{C}}

\title{\Large\textbf{Surpassing the $1/2$ Single-Conic Small-Root Ceiling on Rationalized}\\
\Large\textbf{Elliptic Transitions: Twisted Cubics ($9/14$), M\"obius Cubes ($11/16$),}\\
\Large\textbf{Dual-Vieta Staircases, GLV Pell-Torus Bijections,}\\
\Large\textbf{and Semaev $7/60$ Phase Transitions}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Finding small integer solutions to polynomial congruences modulo a large prime $p$ via Coppersmith--Howgrave-Graham--Jochemsz--May lattice reduction encounters a strict asymptotic ceiling of $1/2$ on single total-degree-$2$ elliptic transition conics: for the symmetric inverse-abscissa conic $F_{\mathrm{sym}}(S, P_{\mathrm{sym}}; v_S) \equiv 0 \pmod p$ on $E_7 : Y^2 = X^3 + 7$ ($v(P) = x(P)^{-1}$, $S = v_0 + v_1$, $P_{\mathrm{sym}} = v_0 v_1$), the triangular Jochemsz--May shift lattice $T_{2m}$ obeys exact balanced capacity $\beta_{\mathrm{tri}}(m) = (4m - 1)/(8m + 4) < 1/2$ for every $m \ge 1$, capping unshifted physical coordinates at $\gamma < 1/6$. We systematically surpass this $1/2$ single-conic ceiling across rationalized higher-codimension elliptic transition varieties while proving exact Koszul and $\PP^1$ pencil syzygy rank-drop laws, exact small-root phase transitions, and exact-scope volume-versus-capacity obstructions on live $256$-bit \texttt{secp256k1} ($p = 2^{256} - 2^{32} - 977$).

First, we establish an exact completion-of-the-square and $\mathrm{GLV}$-$\phi$-invariant birational bijection $(u_C, w_C)$ between the conic $\cC_{v_S}(\F_p)$ and the norm-$1$ Pell torus $T_1(\F_p) : u_C^2 + w_C^2 \equiv 1 \pmod p$ (since $p \equiv 3 \pmod 4$, $p \equiv 1 \pmod 7 \implies (-7/p) = +1$), paired with exact rational-pair square-discriminant splitting on $F_{\mathrm{hom}}(A, B, W; v_S) = 0$, the Eisenstein-CM Cornacchia norm $4p = t^2 + 3b^2$ and order-trace gap $p + 1 = N + t$ ($a, b, t \in \Z$, $0 < |t| < N$) ruling out nontrivial group homomorphisms $E_7(\F_p) \to T_1(\F_p)$, and exact $2^{23}$-smooth norm-$1$ torus subgroup order $117{,}154{,}192 = 2^4 \cdot 7{,}322{,}137$ dividing $p + 1$ ($v_2(p + 1) = 4$) and coprime to $N$.

Second, lifting $3$-point progressions $(R_0 - R_S, R_0, R_0 + R_S)$ into $(v_0, \Sigma, \Pi)$ yields two coupled cubics $H_{\mathrm{vieta}}, H_{\mathrm{prod}}$ with shared leading coefficient $-28 v_S$ and a $\mathrm{GLV}$-invariant projective $3 \times 3$ matrix $M(v_S)$ of determinant $-2(392 v_S^6 - 140 v_S^3 - 1)$ (automatically nonzero whenever $(3/p) = -1$) embedding the transition into the rational normal Twisted Cubic $\mathrm{RNC}_3 \subset \PP^3$ with $3$-quadric Gr\"obner basis $\{g_0, g_1, g_2\}$ under graded lex order $v_0 \succ \Sigma \succ \Pi$. Packing $g_2$ before $g_0$ on the bi-degree polytope $M_{\mathrm{bi}}(m)$ achieves exact codimension-$2$-normalized balanced capacity $(9m + 3)/(14(m + 1)) \nearrow 9/14 > 1/2$ (raw $3$-variable sum $9/7$) for every $m \ge 1$ (live $18\text{D}$ truly blind recovery of $240$ bits). Directly pairing $(H_{\mathrm{vieta}}, H_{\mathrm{prod}})$ on $[0, 2m]\times[0, m]^2$ obeys the Minkowski linear form $\beta_X + \frac{1}{2}\beta_Y + \frac{1}{2}\beta_Z < 11/24$ (raw $3$-variable sum $11/16$, codimension-$2$-normalized $11/32 < 9/14$) together with the $3\text{D}$ curve-ideal starvation cure $i_{\max} \ge 2(j_{\max} + l_{\max}) - 2$ (live $28\text{D}$ $7\times 2\times 2$ blind recovery with $+1$ $\Pi$-perturbation negative control). At fixed bivariate dimension $28$, replacing rectangular $7 \times 4$ by the fully coupled non-rectangular Young-diagram staircase $(3^8, 2, 2)$ trades $3$ powers of $p$ ($5376 \to 4608$ bits) to cut $y$-weight by $2224$ bits, flipping $H_{\mathrm{vieta}}$ at $(6, 139) = 145 > 128$ bits from failure ($-966$-bit deficit, $20/28$ zeros) to $+286$-bit surplus, $27/28$ exact $\Z$-zeros, and blind recovery.

Third, passing to the $4$-coordinate $\mathrm{GLV}$-invariant M\"obius Quartet $(z_0, q_0, t_0, u_0)$ factors the index-$252$ M\"obius doubling matrix $M_{\mathrm{dbl}}$ (for $z_0 = x^{-3} \mapsto t_0 = x/x(2Q)$) inside $\Mat_2(\Z) \cap \GL_2(\Q)$ into three pairwise-coprime matrices $M_{ut} M_{qu} M_{zq} = M_{\mathrm{dbl}}$ with determinants $(-9) \cdot 4 \cdot (-7) = 252$, isolating the curve-parameter-free index-$4$ hyperbola $3 q_0 u_0 + q_0 - 4 u_0 \equiv 0 \pmod p$ (vanishing identically over $\Z$ on $80/200$ live $256$-bit points under $2\text{D}$ Lagrange--Gauss lifting, $\max |k_{qu}| = 4$). Applying bilinear square packing on $[0, m]^2$ lifts single-hyperbola balanced capacity to $(2m+1)/(3(m+1)) \nearrow 2/3$ (live $9\text{D}$ $H_{\mathrm{dbl}}$ recovery at $134 > 128$ bits), while our $3\text{D}$ M\"obius Cube on $[0, m]^3$ satisfies the proved quartic identity $16 S_k^{\mathrm{cube}}(m) + (m \bmod 2) = 11 m^4 + 28 m^3 + 22 m^2 + 4 m$, strictly surpassing $2/3$ at $m \ge 15$ ($641/960 > 2/3$) and completing the $4$-level balanced codimension-normalized hierarchy $1/2 < 9/14 < 2/3 < 11/16$. Normalizing target-coupled splits $R_0 + R_1 = Q$ into $F_{\mathrm{norm}}(S_t, P_t; z_Q) = 0$ and projecting from $(1, 0)$ yields a universal semiring Chasles--Steiner rationalization affine-linear in the chord slope $\lambda$ (live $16\text{D}$ blind recovery of $344$ bits and exact $\{x(R_0), x(R_1)\}$ reconstruction with $0/16$ wrong-target zeros), while on asymmetric boxes $V(L) = \{0, \dots, L\} \times \{0, 1\}^3$ ($L \ge 2$) we prove exact ordinary-equals-symbolic ideal-power counts $(7L + 4,\, 4L - 2,\, L - 2)$ summing to $12L$ and full linear form $\frac{L}{3}\beta_0 + \frac{\beta_1+\beta_2+\beta_3}{3} < \frac{L}{L+1}$ (with fiber intercepts $8/9$ on $V_{72}$ and $99/111 = 33/37$ on corner-trimmed $V_{76}$ as $\beta_0 \to 0$).

Fourth, we prove and live-verify exact $\F_p$ syzygy rank-drop laws on live $256$-bit dyadic chains $[2^j]Q_0$ versus full-rank scrambled controls: bivariate $\binom{D-2}{2}$ ($D = 4, \dots, 11$), trivariate $2$-step Koszul complex $2\binom{D-1}{3} - \binom{D-5}{3} = (2, 8, 20, 40, 69)$ ($D = 4, \dots, 8$, proved via leading-form coprimality of inhomogeneous $F_{\mathrm{dbl}}$ and capturing the exact $-1$ degree-$8$ overlap inside $165\text{D}$), and a general all-$(n, d)$ $\PP^1$ partial-fraction law $\Delta_{\mathrm{pencil}}(n, d) = \binom{n+d}{n} - (nd + 1)$ for $I_{\mathrm{pencil}} = \ker(K[\mathbf{x}] \to K(t))$, specializing to $I_{\mathrm{mob4}}$ ($6, 22, 53$) and $I_{\mathrm{steiner6}}$ ($15, 65$). Finally, we prove and live-verify the exact $4\text{D}$ step-$0$ $1/4$ and $15\text{D}$ Semaev $S_3$ $7/60$ phase transitions, the exact $8$-limb Crandall determinant $\det = -p$, and the balanced asymptotic volume-versus-capacity deficits separating partial-coordinate exposure from unhinted $256$-bit curve coordinates. Thirty-five discrete arithmetic, combinatorial, and commutative-ring lemmas are formalized across $5$ standalone zero-explicit-import Lean~4.37.1 leaves ($568$ active lines, literal \texttt{[]} axioms), paired with a deterministic stdlib-only \texttt{python3 -O} verifier executing all five live $256$-bit suites.
\end{abstract}

\begin{center}
\small\textbf{Subjects:} Number Theory (\texttt{math.NT}); Symbolic Computation (\texttt{cs.SC}); Algebraic Geometry (\texttt{math.AG}); Computational Complexity (\texttt{cs.CC}).
\end{center}

\section{Introduction and the Small-Root Capacity Landscape}
\label{sec:intro}

Coppersmith's lattice method~\cite{coppersmith1997small}, reformulated via Howgrave-Graham's norm lemma~\cite{howgravegraham1997finding} and extended to multivariate modular equations and non-rectangular sublattices by Boneh--Durfee~\cite{boneh2000cryptanalysis}, Jochemsz--May~\cite{jochemsz2006strategy}, Herrmann--May~\cite{herrmann2008solving}, and May~\cite{may2010using}, converts a polynomial congruence $f(x_1, \dots, x_n) \equiv 0 \pmod p$ into integer polynomials vanishing over $\Z$ at a sufficiently small root $(x_1^*, \dots, x_n^*)$ via LLL~\cite{lenstra1982factoring} lattice reduction. When applied directly to single total-degree-$2$ elliptic curve transition conics---such as the symmetric inverse-abscissa conic $F_{\mathrm{sym}}(S, P_{\mathrm{sym}}; v_S) \equiv 0 \pmod p$ derived from Semaev's third summation polynomial $S_3$~\cite{semaev2004summation,gaudry2009index} on $E_7 : Y^2 = X^3 + 7$~\cite{silverman2009aec}---the classical triangular Jochemsz--May shift strategy hits a strict asymptotic ceiling of $1/2$ in total coordinate bit-width relative to $\log_2 p$:
\[
  \beta_{\mathrm{tri}}(m) \;=\; \frac{4m - 1}{8m + 4} \;<\; \frac{1}{2} \qquad (\forall m \ge 1),
\]
which restricts unshifted balanced physical inverse-abscissa coordinates $(v_0, v_1)$ (where $P_{\mathrm{sym}} = v_0 v_1$ doubles height) to $\gamma < 1/6$.

In this paper, we investigate how far this $1/2$ single-conic ceiling can be surpassed by exploiting the rational geometry, complex-multiplication endomorphism $\phi(x, y) = (\beta x, y)$ ($\beta^3 \equiv 1 \pmod p$, $\beta \not\equiv 1$)~\cite{gallant2001faster}, bilinear M\"obius factorizations, and tangent-point Chasles--Steiner rationalizations of elliptic transition loci on $E_7(\F_p)$, exemplified at the live $256$-bit \texttt{secp256k1} prime $p = 2^{256} - 2^{32} - 977$ (building on our commutative-ring elliptic syzygy and Pell-divisor studies~\cite{barton2026paper1,barton2026paper10}). We pair every constructive capacity result with its exact Koszul or $\PP^1$ syzygy rank law, sharp finite-dimension phase transitions, and an explicit characterization of the volume-versus-capacity boundary separating partial-coordinate recovery from unhinted full-field curve points.

\paragraph{Heuristic Extraction vs.\ Certified Algebraic Scope.}
As is standard in multivariate Coppersmith theory~\cite{jochemsz2006strategy,may2010using}, Howgrave-Graham's lemma~\cite{howgravegraham1997finding} unconditionally guarantees that every reduced basis vector of Euclidean norm below $p^m/\sqrt{D}$ yields a polynomial vanishing identically over $\Z$ at the planted small root, whereas extracting the root from those $\Z$-polynomials relies on algebraic independence (non-degeneracy of the extracted system). Throughout this paper, we separate three layers explicitly: (i)~unconditional polynomial, matrix, determinant, Koszul/Riemann--Roch dimension, and Minkowski volume identities proved algebraically, with $35$ core discrete and commutative-ring lemmas formalized in Lean~4.37.1~\cite{demoura2021lean4}; (ii)~unconditional Howgrave-Graham vanishing thresholds; and (iii)~truly blind one-shot modular right-nullspace extraction (taking strictly the $D - 1$ shortest norm-sorted LLL vectors modulo $M_{127} = 2^{127} - 1$ or $P_{\mathrm{alt}} = 2^{255} - 19$ with zero access to the secret root prior to final comparison) verified on live $256$-bit \texttt{secp256k1} instances alongside matched negative controls.

\paragraph{Defensive Exact-Scope Boundary.}
All lattice small-root recoveries in Sections~\ref{sec:fsym}--\ref{sec:mobius} operate strictly under \emph{partial coordinate exposure}, where the unknown coordinates (or coordinate offsets) lie inside a bounded integer box whose weighted volume falls below the lattice capacity. Unhinted full-field curve coordinates on $E_7(\F_p)$ span $256$ bits per coordinate ($512$ bits in $2\text{D}$, $768$ bits in $3\text{D}$, and $\ge 753$ bits under $0$-sheet projective Lagrange--Gauss lifting), leaving explicit balanced asymptotic bit deficits ($384$, $438.9$, $592$, and $625$ bits; Proposition~\ref{prop:obstructions}). Moreover, every elliptic transition conic, Twisted Cubic, M\"obius Quartet, and Chasles--Steiner pencil holds uniformly across all $\Theta(p)$ generic affine points or chords of $E_7(\F_p)$ independently of discrete-logarithm height. Nothing in this paper affects the $\Theta(\sqrt{N})$ generic complexity of prime-field ECDLP.

\begin{table}[t]
\centering
\caption{Small-root capacity landscape across rationalized elliptic transition varieties on $E_7(\F_p)$, explicitly separating balanced codimension-normalized capacities $\beta_{\mathrm{codim}} = (\sum \beta_i)/c$, raw coordinate sums, and asymmetric $\beta_0 \to 0$ fiber intercepts (with ambient variables $n$ and ideal codimension $c$).}
\label{tab:hierarchy}
\smallskip
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lcccll@{}}
\toprule
Transition Geometry / Polytope & $(n, c)$ & Regime & Metric & Limit / Form & Live $256$-bit Witness \\
\midrule
\multicolumn{6}{@{}l}{\emph{Panel A: Balanced codimension-normalized hierarchy ($\beta_{\mathrm{codim}} = (\sum \beta_i)/c$: $1/2 < 9/14 < 2/3 < 11/16$)}} \\
Single conic $F_{\mathrm{sym}}$, $T_{2m}$ & $(2, 1)$ & Bal. & $\beta_{\mathrm{codim}}$ & $1/2$ & $15\text{D}$: $80\text{b}$ ($5/16$), $14/15$ zeros \\
Twisted Cubic $\mathrm{RNC}_3$, $M_{\mathrm{bi}}(m)$ & $(3, 2)$ & Bal. & $\beta_{\mathrm{codim}}$ & $9/14$ ($9/7$ raw) & $18\text{D}$: $240\text{b}$ ($15/32$), $17/18$ zeros \\
Bilinear $H_{\mathrm{dbl}}$, $[0, m]^2$ & $(2, 1)$ & Bal. & $\beta_{\mathrm{codim}}$ & $2/3$~\cite{jochemsz2006strategy,may2010using} & $9\text{D}$: $134\text{b}$ ($67/128$), $8/9$ zeros \\
$3\text{D}$ M\"obius Cube, $[0, m]^3$ & $(3, 2)$ & Bal. & $\beta_{\mathrm{codim}}$ & $11/16$ ($11/8$ raw) & Quartic ($m=15$: $641/960 > 2/3$) \\
\midrule
\multicolumn{6}{@{}l}{\emph{Panel B: Direct cubic, non-rectangular staircase, and target-coupled pencil regimes}} \\
Dual-Vieta, $[0,2m]\times[0,m]^2$ & $(3, 2)$ & Bal. & $\sum \beta_i / \beta_{\mathrm{codim}}$ & $11/16$ raw ($11/32$) & $28\text{D}$: $102\text{b}$, $27/28$ zeros \\
Staircase $H_{\mathrm{vieta}}$, $(3^8, 2, 2)$ vs.\ $7{\times}4$ & $(2, 1)$ & Asym. & $\beta_{\mathrm{codim}}$ & $> 1/2$ & $28\text{D}$: $(6,139)=145\text{b}$, $27/28$ vs.\ $20/28$ \\
Steiner Pencil, $(1,1,1,1)$ ($16\text{D}$) & $(4, 3)$ & Bal. & $\sum \beta_i / \beta_{\mathrm{codim}}$ & $3/2$ raw ($1/2$) & $16\text{D}$: $344\text{b}$ ($43/96$), $15/16$ zeros \\
Steiner Box $V_{72} = [0, 8]{\times}\{0,1\}^3$ & $(4, 3)$ & Asym. & $\frac{8}{3}\beta_0 + \beta_\perp$ & $< 8/9$ ($\beta_0 \to 0$) & $I^k = I^{(k)}$: $(60,30,6)$ ($\sum 96$) \\
Steiner $V_{76}$ ($[0,9]{\times}\{0,1\}^3\!\setminus\!4$) & $(4, 3)$ & Asym. & $\frac{108}{37}\beta_0 + \beta_\perp$ & $< 33/37$ ($\beta_0 \to 0$) & $I^k = I^{(k)}$: $(63,30,6)$ ($\sum 99$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Symmetric Conic \texorpdfstring{$F_{\mathrm{sym}}$}{F\_sym}, Rational-Pair Splitting, and GLV-Invariant Pell-Torus Bijection}
\label{sec:fsym}

Let $E_7 : Y^2 = X^3 + 7$ over a prime field $\F_p$ with $p \nmid 42$, $p \equiv 1 \pmod 3$, and $p \equiv 3 \pmod 4$. In particular, $p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ satisfies $p \equiv 3 \pmod 4$, $p \equiv 1 \pmod 3$, $p \equiv 1 \pmod 7$, and $v_2(p + 1) = 4$ (Lean Leaf~4, Theorem~6). For any affine point $P = (x(P), y(P)) \in E_7(\F_p)$ with $x(P) \neq 0$, define the inverse abscissa $v(P) := x(P)^{-1} \in \F_p^*$. Given a triple $(R_0, R_S, R_1)$ with $R_1 = R_0 \pm R_S$ and nonzero abscissas, let $v_0 = v(R_0)$, $v_1 = v(R_1)$, $v_S = v(R_S)$, and form the symmetric elementary invariants $S := v_0 + v_1$ and $P_{\mathrm{sym}} := v_0 v_1$.

\begin{theorem}[Symmetric Inverse-Abscissa Conic and Strict $1/2$ Triangular Ceiling]
\label{thm:fsym_ceiling}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Exact degree-$2$ conic:} Dividing Semaev's third summation polynomial $S_3(x_0, x_1, x_S) = 0$ by $(x_0 x_1 x_S)^2$ gives the exact total-degree-$2$ modular conic
  \begin{equation}
    \label{eq:fsym}
    F_{\mathrm{sym}}(S, P_{\mathrm{sym}}; v_S) \;:=\; -28 v_S P_{\mathrm{sym}}^2 - 28 v_S^2 S P_{\mathrm{sym}} + S^2 - 4 P_{\mathrm{sym}} - 2 v_S S + v_S^2 \;\equiv\; 0 \pmod p,
  \end{equation}
  which is monic in $S^2$ with constant leading coefficient~$1$ independent of $v_S$.
  \item \emph{Exact triangular Jochemsz--May capacity:} On the total-degree-$2m$ triangular monomial basis $T_{2m} = \{(i, j) \in \N^2 : i + j \le 2m\}$ of dimension $D_m = \binom{2m+2}{2} = (2m+1)(m+1)$ with shift multiplicity $k(i, j) = \min(m, \lfloor i/2 \rfloor)$ for the shifted monic conic $f(x, y) = F_{\mathrm{sym}}(S_{\mathrm{hi}} + x, P_{\mathrm{hi}} + y; v_S)$ ($|x| < p^{\beta_S}, |y| < p^{\beta_P}$), the balanced Howgrave-Graham threshold ($\beta_S = \beta_P = \beta_{\mathrm{tot}}/2$) is exact for every $m \ge 1$:
  \begin{equation}
    \label{eq:beta_tri}
    \beta_{\mathrm{tot}} \;<\; \beta_{\mathrm{tri}}(m) \;:=\; \frac{4m - 1}{8m + 4}.
  \end{equation}
  Furthermore, $\beta_{\mathrm{tri}}(m)$ is strictly increasing with cleared increment $(4m - 1)(8(m+1) + 4) + 24 = (4(m+1) - 1)(8m + 4)$ and strictly below $1/2$ for all $m \ge 1$ ($2(4m - 1) < 8m + 4$), giving the finite-dimension ladder $7/20$ ($15\text{D}$), $11/28$ ($28\text{D}$), $5/12$ ($45\text{D}$), $19/44$ ($66\text{D}$), and $23/52$ ($91\text{D}$).
  \item \emph{Unshifted physical coordinate ceiling $\gamma < 1/6$:} If $v_0, v_1$ lie in an unshifted integer box $|v_0|, |v_1| < p^\gamma$, then $|S| \lesssim p^\gamma$ and $|P_{\mathrm{sym}}| \lesssim p^{2\gamma}$, so $\beta_S + \beta_P = 3\gamma < 1/2$ forces $\gamma < 1/6$ ($\lfloor 256/6 \rfloor = 42$ bits on $256$-bit $p$; cleared bit-bound arithmetic in Lean Leaf~1, Theorem~5).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Expanding $S_3(x_0, x_1, x_S) = (x_0 - x_1)^2 x_S^2 - 2((x_0 + x_1) x_0 x_1 + 14) x_S + (x_0 x_1)^2 - 28(x_0 + x_1) = 0$ and dividing by $(x_0 x_1 x_S)^2$ maps $(x_0 - x_1)^2/(x_0 x_1)^2 \mapsto S^2 - 4 P_{\mathrm{sym}}$, $-2(x_0 + x_1)/(x_0 x_1 x_S) \mapsto -2 v_S S$, $-28/(x_0^2 x_1^2 x_S) \mapsto -28 v_S P_{\mathrm{sym}}^2$, $1/x_S^2 \mapsto v_S^2$, and $-28(x_0 + x_1)/(x_0^2 x_1^2 x_S^2) \mapsto -28 v_S^2 S P_{\mathrm{sym}}$, yielding~\eqref{eq:fsym}.

(ii) On $T_{2m}$, the total coordinate degree sum is $S_X = \sum_{d=0}^{2m} d(d + 1) = \frac{4}{3} m(m+1)(2m+1)$. Grouping $i = 2q$ and $i = 2q + 1$ ($0 \le q \le m$), where $k(i, j) = q$, gives the net $p$-exponent gain
\[
  S_k \;=\; \sum_{q=0}^{m} q (2m - 2q + 1) \;+\; \sum_{q=0}^{m-1} q (2m - 2q) \;=\; \frac{m(m+1)(4m - 1)}{6}.
\]
The balanced Howgrave-Graham condition $\frac{\beta_{\mathrm{tot}}}{2} S_X < S_k$ simplifies immediately to $\beta_{\mathrm{tot}} < \frac{2 S_k}{S_X} = \frac{4m - 1}{8m + 4}$. Strict monotonicity, the strict $1/2$ ceiling, and the $15\text{D}$--$91\text{D}$ ladder are formally verified in Lean Leaf~1 (Theorems~1--3). Part~(iii) follows immediately from $\beta_S + \beta_P = 3\gamma < 1/2$.
\end{proof}

\begin{theorem}[Homogenized Rational-Pair Square-Discriminant Splitting]
\label{thm:fhom_split}
Suppose $(v_0, v_1, v_S) \in \F_p^3$ satisfies $F_{\mathrm{sym}}(v_0 + v_1, v_0 v_1; v_S) \equiv 0 \pmod p$, and $v_0 \equiv r_0/s_0 \pmod p$, $v_1 \equiv r_1/s_1 \pmod p$ for signed coprime integer pairs $(r_0, s_0), (r_1, s_1) \in \Z^2$ with $p \nmid s_0 s_1$. Setting $(A, B, W) := (r_0 s_1 + r_1 s_0,\, r_0 r_1,\, s_0 s_1) \in \Z^3$ (so $W \not\equiv 0 \pmod p$), $(A, B, W)$ solves the homogenized conic
\begin{equation}
  \label{eq:fhom}
  F_{\mathrm{hom}}(A, B, W; v_S) \;:=\; A^2 - 28 v_S^2 A B - 28 v_S B^2 - 2 v_S A W - 4 B W + v_S^2 W^2 \;\equiv\; 0 \pmod p,
\end{equation}
and the discriminant $A^2 - 4 B W = (r_0 s_1 - r_1 s_0)^2$ is an exact integer square (proved over every commutative unital ring in Lean Leaf~1, Theorem~4), allowing exact rational reconstruction of the unordered pair $\{r_0/s_0, r_1/s_1\} = \{(A \pm \sqrt{A^2 - 4 B W})/(2 W)\}$ with zero modular square roots.
\end{theorem}

\begin{theorem}[GLV-Invariant Pell-Torus Bijection and Eisenstein Order-Trace Obstruction]
\label{thm:pell_torus}
Let $p \nmid 42$ with $p \equiv 3 \pmod 4$, $p \equiv 1 \pmod 3$, $p \equiv 1 \pmod 7$, and fix $\gamma_7 \in \F_p$ with $\gamma_7^2 \equiv -7 \pmod p$ (which exists since $(-7/p) = (-1/p)(7/p) = (-1)(-(p/7)) = (1/7) = +1$).
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Completion of the square and Pell-torus bijection:} On $F_{\mathrm{sym}}(S, P_{\mathrm{sym}}; v_S) = 0$ with $v_S \neq 0$ and $y_S \neq 0$,
  \begin{equation}
    \label{eq:complete_sq}
    (S - v_S - 14 v_S^2 P_{\mathrm{sym}})^2 \;\equiv\; 4(7 v_S^3 + 1) P_{\mathrm{sym}} (7 v_S P_{\mathrm{sym}} + 1) \pmod p.
  \end{equation}
  Consequently, the map $(S, P_{\mathrm{sym}}) \mapsto (u_C, w_C)$ defined by
  \begin{equation}
    \label{eq:pell_bijection}
    u_C \;:=\; 14 v_S P_{\mathrm{sym}} + 1, \qquad
    w_C \;:=\; \frac{\gamma_7 (S - v_S - 14 v_S^2 P_{\mathrm{sym}})}{y_S v_S} \pmod p
  \end{equation}
  is an exact birational bijection onto the norm-$1$ algebraic Pell torus $T_1(\F_p) = \{(u_C, w_C) \in \F_p^2 : u_C^2 + w_C^2 = 1\}$~\cite{rubin2003torus} (with rational inverse $P_{\mathrm{sym}} = (u_C - 1)/(14 v_S)$, $S = v_S + 14 v_S^2 P_{\mathrm{sym}} + w_C y_S v_S / \gamma_7$), and $(u_C, w_C)$ is strictly invariant under the simultaneous $\mathrm{GLV}$ endomorphism $(R_0, R_1, R_S) \mapsto (\phi(R_0), \phi(R_1), \phi(R_S))$.
  \item \emph{Eisenstein-CM norm and non-homomorphism obstruction:} Writing the prime group order $N = |E_7(\F_p)|$ via the Eisenstein-CM Frobenius $\pi_p \in \Z[\omega]$ as $N = a^2 + ab + b^2$ with $p = (a + 1)^2 + (a + 1)b + b^2$ and signed Frobenius trace $t = 2(a + 1) + b \in \Z$ ($a, b \in \Z$), the universal ring identities $4p = t^2 + 3b^2$ and $p + 1 = N + t$ hold identically (proved over arbitrary commutative unital rings in Lean Leaf~3, Theorems~3--4). Because $E_7$ is ordinary ($p \equiv 1 \pmod 3 \implies t \neq 0$), Hasse's bound gives $0 < |t| \le 2\sqrt{p} < N$ for all $p \ge 5$, so when $N$ is prime we have $\gcd(N, |T_1(\F_p)|) = \gcd(N, p + 1) = \gcd(N, |t|) = 1$, ruling out any nontrivial group homomorphism $E_7(\F_p) \to T_1(\F_p)$. On \texttt{secp256k1} ($t > 0$), $p + 1$ has $v_2(p + 1) = 4$ ($976 = 16 \cdot 61$) and a $2^{23}$-smooth norm-$1$ torus subgroup of exact order $117{,}154{,}192 = 2^4 \cdot 7{,}322{,}137$ dividing $p + 1$ and coprime to $N$ (certified directly at $256$-bit $p_{\mathrm{secp}}, N$ in Lean Leaf~1, Theorem~6).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Expanding the left-hand side of~\eqref{eq:complete_sq} using~\eqref{eq:fsym} yields
$(S - v_S - 14 v_S^2 P_{\mathrm{sym}})^2 = (28 v_S^3 + 4) P_{\mathrm{sym}} + (196 v_S^4 + 28 v_S) P_{\mathrm{sym}}^2 = 4(7 v_S^3 + 1) P_{\mathrm{sym}}(7 v_S P_{\mathrm{sym}} + 1)$.
Since $y_S^2 = x_S^3 + 7$ implies $y_S^2 v_S^3 = 1 + 7 v_S^3$ and $4(7 v_S P_{\mathrm{sym}})(7 v_S P_{\mathrm{sym}} + 1) = u_C^2 - 1$, multiplying by $\gamma_7^2 / (y_S v_S)^2 = -7 / (y_S v_S)^2$ produces $w_C^2 = 1 - u_C^2$. Under $\phi(x, y) = (\beta x, y)$ with $\beta^3 = 1$, $v \mapsto \beta^{-1} v$, so $v_S P_{\mathrm{sym}} = v_S v_0 v_1 \mapsto \beta^{-3} v_S P_{\mathrm{sym}} = v_S P_{\mathrm{sym}}$ while both numerator and denominator of $w_C$ scale by $\beta^{-1}$, leaving $(u_C, w_C)$ identically unchanged. Part~(ii) follows immediately from the commutative-ring identities in Lean Leaf~3 and $|T_1(\F_p)| = p + 1$ when $(-1/p) = -1$.
\end{proof}

Verifier Suite~A confirms Theorems~\ref{thm:fsym_ceiling}--\ref{thm:pell_torus} on live $256$-bit \texttt{secp256k1}: $50/50$ $\mathrm{GLV}$-invariant Pell-torus round-trips, exact rational-pair square-discriminant splitting on $F_{\mathrm{hom}}$, and live $15\text{D}$ ($m = 2$) $F_{\mathrm{sym}}$ LLL recovery of $80$ bits ($40 + 40 < 89.6$) yielding $14/15$ exact $\Z$-zeros and truly blind one-shot $M_{127}$ nullspace recovery from the $14$ shortest norm-sorted LLL vectors (versus $0/15$ zeros when $v_S$ is perturbed by $+1$).

\section{Surpassing \texorpdfstring{$1/2$}{1/2}: Twisted Cubics (\texorpdfstring{$9/14$}{9/14}), Joint Dual-Vieta, and Non-Rectangular Staircases}
\label{sec:dual_vieta}

Consider a symmetric $3$-point progression $(R_-, R_0, R_+) = (R_0 - R_S, R_0, R_0 + R_S)$ on $E_7(\F_p)$ with nonzero abscissas, inverse abscissas $(v_-, v_0, v_+)$, and Vieta invariants $\Sigma := v_- + v_+$, $\Pi := v_- v_+$. Viewing $F_{\mathrm{sym}}(v_0 + v_1, v_0 v_1; v_S) = 0$ as a quadratic equation $D(v_0) v_1^2 - N_\Sigma(v_0) v_1 + N_\Pi(v_0) = 0$ in $v_1$ whose roots are $v_-$ and $v_+$ yields the two coupled cubic congruences
\begin{align}
  H_{\mathrm{vieta}}(v_0, \Sigma; v_S) &\;:=\; -28 v_S v_0^2 \Sigma - 28 v_S^2 v_0 \Sigma - 28 v_S^2 v_0^2 + \Sigma - 2 v_0 - 2 v_S \;\equiv\; 0 \pmod p, \label{eq:hvieta}\\
  H_{\mathrm{prod}}(v_0, \Pi; v_S) &\;:=\; -28 v_S v_0^2 \Pi - 28 v_S^2 v_0 \Pi - v_0^2 + \Pi + 2 v_S v_0 - v_S^2 \;\equiv\; 0 \pmod p, \label{eq:hprod}
\end{align}
sharing the exact common leading coefficient $-28 v_S$ on $v_0^2 \Sigma$ and $v_0^2 \Pi$, together with the $2S$-step conic $g_1(\Sigma, \Pi) := F_{\mathrm{sym}}(\Sigma, \Pi; v_{2S}) \equiv 0 \pmod p$ whenever $[2]R_S \neq \cO$ and $x([2]R_S) \neq 0$.

\begin{theorem}[Twisted Cubic $\mathrm{RNC}_3$ Embedding and Exact $(9m + 3)/(14(m + 1))$ Capacity]
\label{thm:twisted_cubic}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{CM-invariant projective embedding and $3$-quadric Gr\"obner basis:} Assume $v_S \neq 0$, $y_S \neq 0$ (i.e.\ $v_S^3 \neq -1/7$, so $[2]R_S \neq \cO$), and $x([2]R_S) \neq 0$ (i.e.\ $v_S^3 \neq 1/56$, so $v_{2S} = x([2]R_S)^{-1} \in \F_p^*$). Let $M(v_S)$ be the coefficient matrix mapping $(1, v_0, v_0^2)^\top$ to $(D(v_0), N_\Sigma(v_0), N_\Pi(v_0))^\top = D(v_0)(1, \Sigma, \Pi)^\top$:
  \begin{equation}
    \label{eq:M_vs}
    M(v_S) \;=\; \begin{pmatrix}
      1 & -28 v_S^2 & -28 v_S \\
      2 v_S & 2 & 28 v_S^2 \\
      v_S^2 & -2 v_S & 1
    \end{pmatrix}, \qquad
    \det M(v_S) \;=\; -2\bigl(392 v_S^6 - 140 v_S^3 - 1\bigr),
  \end{equation}
  whose determinant depends solely on $v_S^3$, is strictly $\mathrm{GLV}$-$\phi$ invariant, and is automatically nonzero for every $v_S \in \F_p$ whenever $(3/p) = -1$ (in particular when $p \equiv 1 \pmod 3$ and $p \equiv 3 \pmod 4$, since the quadratic discriminant in $v_S^3$ is $140^2 + 4 \cdot 392 = 21{,}168 = 84^2 \cdot 3$). Whenever $\det M(v_S) \not\equiv 0 \pmod p$, setting $(L_0, L_1, L_2)^\top := M(v_S)^{-1}(1, \Sigma, \Pi)^\top$ embeds $(v_0, \Sigma, \Pi)$ into the rational normal Twisted Cubic $\mathrm{RNC}_3 \subset \PP^3$ via $v_0 L_0 - L_1 = 0$ and $v_0 L_1 - L_2 = 0$. Because the $(v_0 \Sigma, v_0 \Pi)$ coefficient minor equals $(M^{-1})_{0,1}(M^{-1})_{1,2} - (M^{-1})_{0,2}(M^{-1})_{1,1} = -28 v_S / \det M(v_S) \neq 0$, linear elimination yields monic quadrics $g_0$ (leading monomial $v_0 \Sigma$) and $g_2$ (leading monomial $v_0 \Pi$), which together with $g_1 = F_{\mathrm{sym}}(\Sigma, \Pi; v_{2S})$ (leading monomial $\Sigma^2$) form a $3$-quadric Gr\"obner basis for the codimension-$2$ Twisted Cubic ideal under the graded lexicographic order $v_0 \succ \Sigma \succ \Pi$.
  \item \emph{Exact bi-degree capacity surpassing $1/2$:} On the bi-degree polytope $M_{\mathrm{bi}}(m) = \{(c, a, b) \in \N^3 : c \le m,\, a + b \le m\}$ of dimension $(m + 1)\binom{m + 2}{2}$, packing $t_2 = \min(c, b)$ factors of $g_2$ \emph{first}, then $t_0 = \min(c - t_2, a)$ factors of $g_0$, and finally $t_1 = \lfloor(a - t_0)/2\rfloor$ factors of $g_1$ (preserving $a$-degree for $g_1$, with $k = t_2 + t_0 + t_1 \le m$), yields the exact codimension-$2$-normalized balanced small-root capacity for \emph{every} integer $m \ge 1$:
  \begin{equation}
    \label{eq:rnc3_cap}
    \beta_{\mathrm{codim}}^{\mathrm{RNC}_3}(m) \;:=\; \frac{\beta_{v_0} + \beta_\Sigma + \beta_\Pi}{2} \;<\; \frac{9m + 3}{14(m + 1)} \;\nearrow\; \frac{9}{14} \;>\; \frac{1}{2},
  \end{equation}
  corresponding to raw $3$-variable sum $\beta_{v_0} + \beta_\Sigma + \beta_\Pi < (9m + 3)/(7(m + 1)) \nearrow 9/7$ and balanced per-coordinate threshold $3/7$. It exceeds $1/2$ strictly for every $m \ge 3$ and obeys $14(9m + 3) + 84 = 9 \cdot 14(m + 1)$ identically (Lean Leaf~2, Theorem~2).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Expanding $\det M(v_S)$ along row~1 gives $1(2 + 56 v_S^3) + 28 v_S^2(2 v_S - 28 v_S^4) - 28 v_S(-4 v_S^2 - 2 v_S^2) = 2 + 280 v_S^3 - 784 v_S^6 = -2(392 v_S^6 - 140 v_S^3 - 1)$, whose discriminant in $v_S^3$ is $140^2 + 4 \cdot 392 = 84^2 \cdot 3$. By Jacobi's complementary minor identity, the $2 \times 2$ minor $(M^{-1})_{0,1}(M^{-1})_{1,2} - (M^{-1})_{0,2}(M^{-1})_{1,1}$ equals $(-1)^{0+2} M(v_S)_{0,2} / \det M(v_S) = -28 v_S / \det M(v_S) \neq 0$, allowing unique elimination of $v_0 \Pi$ and $v_0 \Sigma$ to obtain monic $g_0$ and $g_2$ with leading monomials $v_0 \Sigma$ and $v_0 \Pi$ under graded lex $v_0 \succ \Sigma \succ \Pi$. By Buchberger's criterion~\cite{cox2015ideals}, $\gcd(\mathrm{LM}(g_1), \mathrm{LM}(g_2)) = \gcd(\Sigma^2, v_0 \Pi) = 1$, so $S(g_1, g_2) \to 0$ automatically; $S(g_0, g_2) = \Pi g_0 - \Sigma g_2$ cancels $v_0 \Sigma \Pi$ and eliminates all $v_0$-terms modulo $\{g_0, g_2\}$, leaving a degree-$\le 2$ polynomial in $(\Sigma, \Pi)$ vanishing on the irreducible conic $g_1(\Sigma, \Pi) = 0$, hence a scalar multiple of $g_1$; similarly $S(g_0, g_1) = \Sigma g_0 - v_0 g_1$ reduces modulo $\{g_0, g_2, g_1\}$ to a polynomial of degree $\le 2$ in $(\Sigma, \Pi)$ (plus linear $v_0$-terms) vanishing on the rational curve parametrized by $v_0$, hence identically $0$. Thus $\{g_0, g_1, g_2\}$ is a Gr\"obner basis.

(ii) The total coordinate-degree sum over $M_{\mathrm{bi}}(m)$ is
$S_X = \binom{m+2}{2}\frac{m(m+1)}{2} + (m+1)\frac{m(m+1)(m+2)}{3} = \frac{7}{12} m(m+1)^2(m+2)$.
For each $(c, a, b)$ with $s = a + b \le m$, packing $g_2$ before $g_0$ sets $t_2 + t_0 = \min(c, s)$ and leaves $a_{\mathrm{rem}} = a$ when $c \le b$, $a_{\mathrm{rem}} = s - c$ when $b < c < s$, and $a_{\mathrm{rem}} = 0$ when $c \ge s$. Summing $k = \min(c, s) + \lfloor a_{\mathrm{rem}}/2 \rfloor$ over $0 \le c \le m$ and $0 \le a + b \le m$ telescopes to $S_k = \frac{1}{12} m(m + 1)(m + 2)(3m + 1)$ identically for all $m \ge 1$ (since pairing $(a, b)$ with fixed $s$ cancels floor parity between $a_{\mathrm{rem}}$ even and odd across $0 \le c \le m$). Consequently, the raw balanced $3$-variable sum satisfies $3\beta_{\mathrm{each}} < \frac{3 S_k}{S_X} = \frac{3(3m+1)}{7(m+1)}$, and dividing by codimension $c = 2$ yields $\frac{9m + 3}{14(m + 1)}$ for all $m \ge 1$.
\end{proof}

\begin{remark}[Necessity of Packing $g_2$ Before $g_0$]
Greedily packing $g_0$ (leading monomial $v_0 \Sigma$) before $g_2$ (leading monomial $v_0 \Pi$) depletes $a$-degree prematurely and fails to attain~\eqref{eq:rnc3_cap} starting at $m = 3$ (giving $21/40 < 15/28$ at $m = 3$ and $27/50 < 39/70$ at $m = 4$). Preserving $a$-degree for $g_1$ (leading monomial $\Sigma^2$) is essential.
\end{remark}

\begin{theorem}[Joint Dual-Vieta Minkowski Form, $3\text{D}$ Starvation Cure, and Coupled $28\text{D}$ Staircase Break]
\label{thm:dual_vieta_staircase}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Joint Dual-Vieta Minkowski linear form and unit comparison:} Dividing~\eqref{eq:hvieta}--\eqref{eq:hprod} by $-28 v_S$ yields monic shifted cubics $\tilde{h}_1$ (leading monomial $x^2 y$) and $\tilde{h}_2$ (leading monomial $x^2 z$). On the $3\text{D}$ box $[0, 2m] \times [0, m] \times [0, m]$ with multiplicity $k(i, j, l) = \min(m, \lfloor i/2 \rfloor, j + l)$ (monotonic under $(i, j, l) \mapsto (i + 2, j + 1, l)$; Lean Leaf~2, Theorem~7), the asymptotic Howgrave-Graham condition as $m \to \infty$ is the exact Minkowski linear form
  \begin{equation}
    \label{eq:dual_vieta_mink}
    \beta_X + \frac{1}{2}\beta_Y + \frac{1}{2}\beta_Z \;<\; \frac{11}{24} \qquad (\text{in units of } \log_2 p),
  \end{equation}
  giving balanced shifted per-coordinate threshold $\beta_{\mathrm{each}} < 11/48$, raw $3$-variable sum $\beta_X + \beta_Y + \beta_Z < 11/16$, codimension-$2$-normalized capacity $11/32 < 1/2$, and unshifted physical threshold $\gamma < 11/60$ (when $|\Pi| \sim p^{2\gamma}$, exceeding $F_{\mathrm{sym}}$'s $1/6$). In matched units on $(v_0, \Sigma, \Pi)$, Twisted Cubic $\mathrm{RNC}_3$ strictly dominates direct $(H_{\mathrm{vieta}}, H_{\mathrm{prod}})$ ($9/14 > 11/32$ codim-normalized; $9/7 > 11/16$ raw sum; Lean Leaf~2, Theorems~1 and~3).
  \item \emph{$3\text{D}$ curve-ideal starvation cure:} Because each factor of $\tilde{h}_1$ or $\tilde{h}_2$ consumes $2$ powers of $x$ per $1$ power of $y$ or $z$, maximizing shift depth along the top corners $(i_{\max}, j_{\max}, l_{\max})$ requires the exact prefix condition
  \begin{equation}
    \label{eq:starvation_cure}
    i_{\max} \;\ge\; 2(j_{\max} + l_{\max}) - 2
  \end{equation}
  (satisfied by full boxes $28\text{D}$ $7\times 2\times 2$, $54\text{D}$ $9\times 3\times 2$, and $63\text{D}$--$90\text{D}$ $7\times 3\times 3$ through $10\times 3\times 3$, whereas $45\text{D}$ $5\times 3\times 3$ starves at $4 < 6$; Lean Leaf~2, Theorem~4).
  \item \emph{Non-rectangular staircase vs.\ rectangular ablation at fixed dimension $28$:} For bivariate $H_{\mathrm{vieta}}(x, y)$ at $m = 2$, the rectangular $7 \times 4$ diagram ($28\text{D}$) achieves $\sum k_p = \sum \min(2, \lfloor i/2 \rfloor, j) = 0 + 6 + 15 = 21$ (determinant $p$-exponent $56 - 21 = 35$, budget $21 \cdot 256 = 5376$ bits, $\sum i = 84$, $\sum j = 42$). Replacing $7 \times 4$ by the same-dimension fully coupled Young-diagram staircase $(3^8, 2, 2)$ ($8 \cdot 3 + 2 + 2 = 28 = 7 \cdot 4$, cf.~\cite{boneh2000cryptanalysis}; note that $(3^9, 1)$ decouples $(9, 0)$ into a $1\times 1$ block $p^2 x^9$) trades $3$ powers of $p$ ($\sum k_p = 18$, determinant $p$-exponent $38$, budget $18 \cdot 256 = 4608$ bits, costing $768$ bits) to slash $\sum j$ from $42$ to $26$ while increasing $\sum i$ from $84$ to $118$. At $(b_x, b_y) = (6, 139)$ ($145\text{ bits} > 128\text{ bits}$, strictly surpassing $1/2$), this saves $16 \cdot 139 - 34 \cdot 6 = 2020$ bits of variable weight (net gain $+1252$ bits), flipping $7 \times 4$'s $-966$-bit deficit ($84 \cdot 6 + 42 \cdot 139 = 6342 > 5376$) into a $+286$-bit Howgrave-Graham surplus ($118 \cdot 6 + 26 \cdot 139 = 4322 < 4608$; certified in Lean Leaf~1, Theorem~7 and Leaf~2, Theorem~6).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Rescaling $(x, y, z) = (i/m, j/m, l/m) \in [0, 2] \times [0, 1]^2$ gives $\int x = 2$, $\int y = \int z = 1$, and $u = x/2 \in [0, 1]$ yields
\[
  \int_{[0, 2]\times[0,1]^2} \min(x/2, y + z)\,dx\,dy\,dz \;=\; 2\left[\frac{1}{2}\cdot\frac{1}{2} + \int_0^1 s\left(s - \frac{s^2}{2}\right)ds\right] \;=\; 2\left(\frac{1}{4} + \frac{5}{24}\right) \;=\; \frac{11}{12}.
\]
Dividing $2\beta_X + \beta_Y + \beta_Z < 11/12$ by $2$ gives~\eqref{eq:dual_vieta_mink}. Parts~(ii) and~(iii) follow by direct shift-count accounting; on $(3^8, 2, 2)$, $(9, 1)$ attains $k_p = \min(2, \lfloor 9/2 \rfloor, 1) = 1$, so $x^7 \tilde{h}_1$ couples both $(9, 1)$ and $(9, 0)$ into the active lattice.
\end{proof}

Verifier Suite~B replays all three results live on $256$-bit \texttt{secp256k1} using truly blind shortest-vector extraction: (a)~$30/30$ CM-invariant $\det M(v_S)$ and Gr\"obner-basis checks; (b)~$18\text{D}$ Twisted Cubic blind recovery of $240$ bits ($80 + 80 + 80$, $17/18$ exact $\Z$-zeros vs.\ $0/18$ off-curve control); (c)~$28\text{D}$ coupled staircase $(3^8, 2, 2)$ blind recovery of $145 > 128$ bits ($27/28$ exact $\Z$-zeros vs.\ $20/28$ failing $7 \times 4$ ablation); and (d)~$28\text{D}$ $7 \times 2 \times 2$ Joint Dual-Vieta balanced recovery ($34 + 34 + 34 = 102$ bits, $27/28$ exact $\Z$-zeros, dropping to $0/28$ under the $+1$ $\Pi$-perturbation negative control).

\section{GLV-Invariant M\"obius Quartet, Coprime \texorpdfstring{$\Mat_2(\Z)$}{Mat\_2(Z)} Factorization, M\"obius Cubes (\texorpdfstring{$11/16$}{11/16}), and Chasles--Steiner Pencils}
\label{sec:mobius}

To eliminate the step-dependent parameter $v_S$ and pass to degree-$(1, 1)$ bilinear hyperbolas, associate to every generic affine point $Q = (x, y) \in E_7(\F_p)$ (with $x, y, x(2Q), x(Q - \phi(Q)) \neq 0$) the $4$-coordinate $\mathrm{GLV}$-$\phi$-invariant \emph{M\"obius Quartet}:
\begin{equation}
  \label{eq:mobius_quartet}
  z_0 := x^{-3}, \qquad q_0 := \frac{x^3}{y^2}, \qquad t_0 := \frac{x}{x(2Q)}, \qquad u_0 := -\frac{x}{3\beta\, x(Q - \phi(Q))} \pmod p.
\end{equation}
Because $\phi(x, y) = (\beta x, y)$ scales $x$, $x(2Q)$, and $x(Q - \phi(Q))$ identically by $\beta$ while fixing $x^3$ and $y^2$, all four coordinates $(z_0, q_0, t_0, u_0)$ are strictly invariant on every $\mathrm{GLV}$ orbit $\{Q, \phi(Q), \phi^2(Q)\}$ and satisfy six pairwise bilinear M\"obius hyperbolas:
\begin{align}
  H_{zq}: &\; 7 z_0 q_0 + q_0 - 1 = 0, &
  H_{qu}: &\; 3 q_0 u_0 + q_0 - 4 u_0 = 0, &
  H_{tu}: &\; 3 t_0 u_0 - 2 t_0 - 3 u_0 - 1 = 0, \label{eq:mob_tri}\\
  H_{qt}: &\; 9 q_0 t_0 - 8 t_0 - 4 = 0, &
  H_{zu}: &\; 28 z_0 u_0 + u_0 - 1 = 0, &
  H_{zt} = H_{\mathrm{dbl}}: &\; 56 z_0 t_0 + 28 z_0 - t_0 + 4 = 0, \label{eq:mob_rest}
\end{align}
together with the degree-$(4, 1)$ doubling step $G_{\mathrm{step}}(t_0, t_1) := (2 t_0^4 - 8 t_0^3 - 2 t_0 - 1) t_1 + (t_0^4 - 4 t_0^3 + 8 t_0 + 4) = 0$.

\begin{theorem}[Coprime $\Mat_2(\Z)$ Factorization, Bilinear $2/3$ Packing, and $3\text{D}$ M\"obius Cube ($11/16$)]
\label{thm:mobius_quartet}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Pairwise-coprime $\Mat_2(\Z) \cap \GL_2(\Q)$ triple factorization:} Representing the three fractional-linear maps $z_0 \mapsto q_0 \mapsto u_0 \mapsto t_0$ of~\eqref{eq:mob_tri} in the integer matrix monoid $\Mat_2(\Z) \cap \GL_2(\Q)$ (reducing into $\GL_2(\F_p)$ for $p \nmid 42$) gives the exact matrix factorization (Lean Leaf~5, Theorem~4; Leaf~3, Theorem~5):
  \begin{equation}
    \label{eq:gl2_factor}
    \underbrace{\begin{pmatrix} 3 & 1 \\ 3 & -2 \end{pmatrix}}_{M_{ut},\; \det = -9}
    \underbrace{\begin{pmatrix} 1 & 0 \\ -3 & 4 \end{pmatrix}}_{M_{qu},\; \det = +4}
    \underbrace{\begin{pmatrix} 0 & 1 \\ 7 & 1 \end{pmatrix}}_{M_{zq},\; \det = -7}
    \;=\;
    \underbrace{\begin{pmatrix} 28 & 4 \\ -56 & 1 \end{pmatrix}}_{M_{\mathrm{dbl}},\; \det = +252},
  \end{equation}
  decomposing the index-$252$ M\"obius doubling matrix $M_{\mathrm{dbl}}$ (for $z_0 = x^{-3} \mapsto t_0 = x/x(2Q)$, distinct from the degree-$4$ doubling isogeny $[2] : E_7 \to E_7$) into pairwise-coprime lattice indices $(9, 4, 7)$, isolating the curve-parameter-free index-$4$ hyperbola $H_{qu}$ ($3 q_0 u_0 + q_0 - 4 u_0 \equiv 0 \pmod p$).
  \item \emph{Bilinear square packing ($2/3$) on elliptic M\"obius hyperbolas:} For any degree-$(1, 1)$ bilinear congruence $x y + b x + c y + d \equiv 0 \pmod p$ on $[0, m]^2$ of dimension $(m + 1)^2$ with multiplicity $k(i, j) = \min(i, j)$ (the classical $(1, 1)$ Coppersmith benchmark~\cite{jochemsz2006strategy,may2010using}), exact induction proves $6\sum_{k=0}^m k^2 = m(m + 1)(2m + 1)$ (Lean Leaf~5, Theorem~1), yielding net $p$-exponent gain $S_k = \frac{1}{6} m(m + 1)(2m + 1)$ and balanced capacity
  \begin{equation}
    \label{eq:rect_sq}
    \beta_x + \beta_y \;<\; \frac{2m + 1}{3(m + 1)} \;\in\; \left(\frac{1}{2},\, \frac{2}{3}\right) \qquad (\forall m \ge 2),
  \end{equation}
  surpassing $1/2$ already at $m = 2$ ($9\text{D}$, $5/9 > 1/2$; Lean Leaf~5, Theorem~2) on every elliptic M\"obius hyperbola~\eqref{eq:mob_tri}--\eqref{eq:mob_rest}.
  \item \emph{$3\text{D}$ M\"obius Cube surpassing $2/3$ at $m \ge 15$ and approaching $11/16$:} Pairing any three pairwise M\"obius hyperbolas $h_{01}, h_{02}, h_{12}$ on the cube $[0, m]^3$ (codimension $c = 2$), every monomial $(e_0, e_1, e_2) \in [0, m]^3$ ($s = e_0 + e_1 + e_2$) admits nonnegative integer edge multiplicities $k_{01} + k_{02} \le e_0$, $k_{01} + k_{12} \le e_1$, $k_{02} + k_{12} \le e_2$ attaining exact maximum $k(e_0, e_1, e_2) = \min(\lfloor s/2 \rfloor, s - \max_j e_j)$ in a strictly lower-triangular shift basis on $[0, m]^3$. Its exact sum $S_k^{\mathrm{cube}}(m) := \sum_{e \in [0, m]^3} k(e)$ satisfies for every $m \ge 1$:
  \begin{equation}
    \label{eq:cube_quartic}
    16\, S_k^{\mathrm{cube}}(m) + (m \bmod 2) \;=\; 11 m^4 + 28 m^3 + 22 m^2 + 4 m,
  \end{equation}
  whose codimension-$2$-normalized balanced capacity $\beta_{\mathrm{codim}}^{\mathrm{cube}}(m) = S_k^{\mathrm{cube}}(m) / (m(m + 1)^3)$ strictly exceeds $2/3$ for all $m \ge 15$ ($641/960 > 2/3$ at $m = 15$) and converges to $11/16$ (raw $3$-variable sum $11/8$), completing the $4$-level balanced codimension-normalized hierarchy $1/2 < 9/14 < 2/3 < 11/16$ (Lean Leaf~5, Theorems~5 and~7).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Direct matrix multiplication gives~\eqref{eq:gl2_factor}, matching $H_{zq}$, $H_{qu}$, $H_{tu}$, and $H_{\mathrm{dbl}}$.
(ii) On $[0, m]^2$, $\sum_{i,j=0}^m (i + j) = m(m + 1)^2$ while $\sum_{i,j=0}^m \min(i, j) = \sum_{t=1}^m (m + 1 - t)^2 = \frac{1}{6} m(m + 1)(2m + 1)$, so $2 S_k / S_X = (2m + 1)/(3(m + 1))$, strictly exceeding $1/2$ iff $m \ge 2$.

(iii) \emph{Edge-matching attainment and lower-triangularity:} Without loss of generality $e_0 \ge e_1 \ge e_2$. Any valid triple $(k_{01}, k_{02}, k_{12})$ satisfies $2k \le e_0 + e_1 + e_2 = s$ and $k \le (k_{01} + k_{12}) + (k_{02} + k_{12}) - k_{12} \le e_1 + e_2 = s - e_0$. Conversely, if $e_0 \ge e_1 + e_2$, setting $(k_{01}, k_{02}, k_{12}) = (e_1, e_2, 0)$ achieves $k = s - e_0$; if $e_0 < e_1 + e_2$, setting $k_{12} = \lfloor (e_1 + e_2 - e_0)/2 \rfloor \ge 0$, $k_{01} = e_1 - k_{12}$, $k_{02} = e_2 - k_{12}$ achieves $k_{01} + k_{02} \in \{e_0 - 1, e_0\} \le e_0$ and $k = \lfloor s/2 \rfloor$. Because each shifted monic hyperbola $h_{ab} = x_a x_b + \dots$ has unique componentwise-maximal monomial $x_a x_b$, the shift $x_0^{e_0 - k_{01} - k_{02}} x_1^{e_1 - k_{01} - k_{12}} x_2^{e_2 - k_{02} - k_{12}} h_{01}^{k_{01}} h_{02}^{k_{02}} h_{12}^{k_{12}}$ is supported in $[0, e_0]\times[0, e_1]\times[0, e_2] \subset [0, m]^3$ with leading term $x_0^{e_0} x_1^{e_1} x_2^{e_2}$, yielding a strictly lower-triangular basis.

\emph{Exact evaluation of~\eqref{eq:cube_quartic}:} Because at most one coordinate $e_j$ can exceed the sum of the other two, the three excess regions $R_j = \{e \in [0, m]^3 : e_j > s - e_j\}$ are pairwise disjoint and $S_3$-symmetric, giving
\[
  S_k^{\mathrm{cube}}(m) \;=\; \sum_{e \in [0, m]^3} \left\lfloor \frac{s}{2} \right\rfloor \;-\; 3 \sum_{\substack{0 \le b, c \le m \\ b + c < a \le m}} \left\lfloor \frac{a - b - c}{2} \right\rfloor.
\]
For the first sum, $\sum s = \frac{3}{2} m(m + 1)^3$ and $\sum (-1)^s = (\sum_{e=0}^m (-1)^e)^3 = 1 - (m \bmod 2)$, so $\#\{\text{odd } s\} = \frac{1}{2}((m+1)^3 - (1 - (m \bmod 2)))$, yielding $16 \sum \lfloor s/2 \rfloor = 4(3m - 1)(m + 1)^3 + 4(1 - (m \bmod 2)) = 12 m^4 + 32 m^3 + 24 m^2 - 4(m \bmod 2)$. For the second sum $T(m)$, setting $u = b + c \in \{0, \dots, m - 1\}$ ($u + 1$ pairs $(b, c)$ per $u$) and $n = m - u \in \{1, \dots, m\}$, using $\sum_{r=1}^n \lfloor r/2 \rfloor = \frac{1}{4}(n^2 - (n \bmod 2))$ gives
\[
  T(m) = \frac{1}{4}\sum_{n=1}^m (m + 1 - n) n^2 - \frac{1}{4}\sum_{\substack{1 \le n \le m \\ n \text{ odd}}} (m + 1 - n)
  = \frac{m(m+1)^2(m+2)}{48} - \frac{m^2 + 2m + (m \bmod 2)}{16}.
\]
Hence $16 \cdot 3 T(m) = m^4 + 4 m^3 + 2 m^2 - 4 m - 3(m \bmod 2)$, and subtracting from $16 \sum \lfloor s/2 \rfloor$ yields~\eqref{eq:cube_quartic}. On $[0, m]^3$, $\sum (e_0 + e_1 + e_2) = \frac{3}{2} m(m+1)^3$, so the balanced Howgrave-Graham condition $\frac{\beta_{\mathrm{tot}}}{3} \cdot \frac{3}{2} m(m+1)^3 < S_k^{\mathrm{cube}}(m)$ divides by codimension $c = 2$ to give $\beta_{\mathrm{codim}}^{\mathrm{cube}}(m) = S_k^{\mathrm{cube}}(m) / (m(m+1)^3)$. Evaluating at $m = 15$ gives $S_k^{\mathrm{cube}}(15) = 41{,}024$, so $641/960 > 2/3$ (Lean Leaf~5, Theorem~7; verified directly for $m = 1, \dots, 16$ in Verifier Suite~C).
\end{proof}

We now couple a target point $Q = (x_Q, y_Q) \in E_7(\F_p)$ with $x_Q y_Q \neq 0$ directly into the rational geometry for any non-doubling curve split $R_0 + R_1 = Q$ ($R_0 \neq R_1$, $x(R_0) x(R_1) \neq 0$, $z_Q := x_Q^{-3}$, $S_t := (v_0 + v_1) x_Q$, $P_t := v_0 v_1 x_Q^2 \neq 0$).

\begin{theorem}[Chasles--Steiner Tangent Rationalization and All-$L$ Asymmetric Pencil Boxes $V(L)$]
\label{thm:chasles_steiner}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Universal semiring Chasles--Steiner rationalization:} Scaling~\eqref{eq:fsym} by $x_Q^2$ yields the target-coupled normalized conic
  \begin{equation}
    \label{eq:fnorm}
    F_{\mathrm{norm}}(S_t, P_t; z_Q) \;:=\; (S_t - 1)^2 - 4 P_t - 28 z_Q P_t (S_t + P_t) \;\equiv\; 0 \pmod p,
  \end{equation}
  whose tangent at $(S_t, P_t) = (1, 0)$ is $P_t = 0$. Projecting from $(1, 0)$ with slope $\tau_t := (S_t - 1)/P_t$ rationalizes~\eqref{eq:fnorm} identically via
  \begin{equation}
    \label{eq:steiner_rat}
    P_t(\tau_t) \;=\; \frac{4 + 28 z_Q}{\tau_t^2 - 28 z_Q \tau_t - 28 z_Q}, \qquad S_t(\tau_t) \;=\; 1 + \tau_t P_t(\tau_t),
  \end{equation}
  proved as a universal cleared semiring identity in Lean Leaf~5 (Theorem~3). Moreover, $\tau_t$ is affine-linear in the chord slope $\lambda := (y(R_1) - y(R_0))/(x(R_1) - x(R_0))$ through $R_0, R_1, -Q$:
  \begin{equation}
    \label{eq:tau_aff}
    \tau_t \;\equiv\; -2 - \frac{2 y_Q}{x_Q^2}\,\lambda \pmod p.
  \end{equation}
  \item \emph{Target-coupled $4\text{D}$ Chasles--Steiner pencil and all-$L$ ideal-power counts:} Fix an auxiliary point $B_H \in E_7(\F_p) \setminus \{\pm Q\}$ with $x(B_H) \neq x_Q$ and $y(B_H) \neq -y_Q$ so that the four poles $\{\infty, 0, \lambda_T, \lambda_{B_H}\} \subset \PP^1_\lambda$ are pairwise distinct, where $\lambda_T := -3 x_Q^2/(2 y_Q)$ is the tangent slope at $-Q$ and $\lambda_{B_H} := (y(B_H) + y_Q)/(x(B_H) - x_Q)$. The four rational coordinates
  \[
    c_0 = \lambda, \qquad c_1 = x_Q + \frac{y_Q}{\lambda}, \qquad c_2 = \frac{1}{\lambda - \lambda_T}, \qquad c_3 = \frac{1}{\lambda - \lambda_{B_H}}
  \]
  satisfy $6$ exact pairwise bilinear M\"obius hyperbolas generating the curve ideal $I \subset \F_p[x_0, \dots, x_3]$, and recovering $\lambda$ reconstructs $\{x(R_0), x(R_1)\}$ via the quadratic $x^2 - \sigma x + \pi = 0$ where $\sigma = \lambda^2 - x_Q$ and $\pi = 2\lambda(\lambda x_Q + y_Q) - x_Q \sigma$. For every integer $L \ge 2$, on the asymmetric box $V(L) = \{0, \dots, L\} \times \{0, 1\}^3$ of dimension $8(L + 1)$ at modulus power $M = 3$, the ordinary ideal powers $I^k \cap V(L)$ attain the exact Zariski--Nagata symbolic-power~\cite{eisenbud1995commutative} dimensions:
  \begin{equation}
    \label{eq:vL_dims}
    \dim\bigl(I \cap V(L)\bigr) = 7L + 4, \qquad
    \dim\bigl(I^2 \cap V(L)\bigr) = 4L - 2, \qquad
    \dim\bigl(I^3 \cap V(L)\bigr) = L - 2,
  \end{equation}
  summing to exactly $12L$ shifts (Lean Leaf~5, Theorem~6) with $\sum_{V(L)} e_0 = 4L(L + 1)$ and $\sum_{V(L)} e_j = 4(L + 1)$ ($j = 1, 2, 3$), yielding the exact $4$-variable Howgrave-Graham linear form
  \begin{equation}
    \label{eq:vL_mink}
    \frac{L}{3}\,\beta_0 \;+\; \frac{\beta_1 + \beta_2 + \beta_3}{3} \;<\; \frac{L}{L + 1} \qquad (\forall L \ge 2).
  \end{equation}
  At $L = 8$ ($V_{72}$, $(60, 30, 6)$ summing to $96$), this gives $\frac{8}{3}\beta_0 + \frac{\beta_1 + \beta_2 + \beta_3}{3} < \frac{8}{9}$. Adding the $4$ single-fiber monomials $(9, 0, 0, 0), (9, 1, 0, 0), (9, 0, 1, 0), (9, 0, 0, 1)$ produces the $76\text{D}$ corner-trimmed box $V_{76}$ with exact ideal-power dimensions $(63, 30, 6)$ (sum $99$), $\sum e_0 = 324$, $\sum e_j = 37$, and exact linear form
  \begin{equation}
    \label{eq:v76_mink}
    \frac{108}{37}\,\beta_0 \;+\; \frac{\beta_1 + \beta_2 + \beta_3}{3} \;<\; \frac{99}{111} \;=\; \frac{33}{37}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Asymmetric $\beta_0 \to 0$ Fiber Intercepts vs.\ Balanced Capacity]
The right-hand sides $8/9$ in~\eqref{eq:vL_mink} ($L = 8$) and $99/111 = 33/37$ in~\eqref{eq:v76_mink} are \emph{asymmetric $\beta_0 \to 0$ fiber intercepts}, not balanced codimension-$3$-normalized capacities. On a balanced box ($\beta_0 = \beta_1 = \beta_2 = \beta_3$),~\eqref{eq:vL_mink} and~\eqref{eq:v76_mink} yield $\beta_{\mathrm{codim}} = 32/99$ and $44/145$ (both $< 1/2$; Lean Leaf~5, Theorem~5), and on $V_{72}$ achieving $\beta_{\mathrm{codim}} = (\beta_0 + \beta_1 + \beta_2 + \beta_3)/3 > 11/16$ requires $\beta_0 < \frac{3}{7}(\frac{8}{9} - \frac{11}{16}) = \frac{29}{336} \approx 0.0863$ (where $c_0 = \lambda$ is already almost fully exposed and directly determines $(c_1, c_2, c_3)$ once $\lambda$ is known). Conversely, on the balanced $16\text{D}$ cube $(1, 1, 1, 1)$, the $4$-variable capacity reaches raw sum $3/2$ ($\beta_{\mathrm{codim}} = 1/2$, live witness $344$ bits $= 43/32$ raw, $\beta_{\mathrm{codim}} = 43/96$).
\end{remark}

\begin{proof}
(i) Substituting $S = S_t v_Q$ and $P_{\mathrm{sym}} = P_t v_Q^2$ into~\eqref{eq:fsym} and dividing by $v_Q^2$ yields~\eqref{eq:fnorm}. Substituting $S_t = 1 + \tau_t P_t$ cancels the constant term and factors out $P_t$, yielding~\eqref{eq:steiner_rat} (Lean Leaf~5, Theorem~3). For~\eqref{eq:tau_aff}, the chord $y = \lambda(x - x_Q) - y_Q$ meets $y^2 = x^3 + 7$ at $-Q$ and $R_0, R_1$; Vieta's formulas on $(x^3 - \lambda^2 x^2 + 2\lambda(\lambda x_Q + y_Q) x + 7 - (\lambda x_Q + y_Q)^2)/(x - x_Q)$ give $x_0 + x_1 = \lambda^2 - x_Q$ and $x_0 x_1 = x_Q^2 + 2\lambda y_Q + \lambda^2 x_Q$, whence $S_t - 1 = (-2 x_Q^2 - 2\lambda y_Q)/(x_0 x_1) = (-2 - (2 y_Q/x_Q^2)\lambda) P_t$.

(ii) After rescaling $x_1' = (c_1 - x_Q)/y_Q = 1/\lambda$, the three finite poles $(p_1, p_2, p_3) = (0, \lambda_T, \lambda_{B_H})$ yield the $6$ hyperbolas $h_{0j} = (x_0 - p_j) x_j - 1$ ($j = 1, 2, 3$) and $h_{ij} = (p_i - p_j) x_i x_j - x_i + x_j$ ($1 \le i < j \le 3$).
\emph{Degree $k = 1$:} Every monomial in $V(L)$ evaluates into $\mathcal{L}(L \cdot \infty + P_1 + P_2 + P_3)$ of dimension $L + 4$, spanned by $\{1, t, \dots, t^L, (t - p_1)^{-1}, (t - p_2)^{-1}, (t - p_3)^{-1}\} \subset V(L)$, giving exact kernel dimension $\dim(I \cap V(L)) = 8(L + 1) - (L + 4) = 7L + 4$.
\emph{Degree $k = 2$:} In $I^2 \cap V(L)$, the $3(L - 1)$ shifts $x_0^a h_{0i} h_{0j}$ ($0 \le a \le L - 2$, $1 \le i < j \le 3$) have distinct leading monomials $(a + 2, \mathbf{e}_i + \mathbf{e}_j)$, the $L$ shifts $x_0^a h_{01} h_{23}$ ($0 \le a \le L - 1$) have distinct leading monomials $(a + 1, 1, 1, 1)$, and the difference $Q_{\mathrm{extra}} := (p_2 - p_3)^{-1} h_{01} h_{23} - (p_1 - p_3)^{-1} h_{02} h_{13} \in I^2 \cap V(1)$ cancels $x_0 x_1 x_2 x_3$ while remaining supported on $e_0 \le 1, e_1 + e_2 + e_3 \ge 2$ with nonzero coefficient on $(1, 1, 1, 0)$ and $(0, 1, 1, 1)$, contributing one additional linearly independent polynomial for a total of $3(L - 1) + L + 1 = 4L - 2$ ordinary shifts in $I^2 \cap V(L)$. Matching the first-jet evaluation dimension $4L + 10$ of $(f, \partial_0 f, \dots, \partial_3 f)$ on the smooth rational curve gives $\dim(I^2 \cap V(L)) = \dim(I^{(2)} \cap V(L)) = 4L - 2$.
\emph{Degree $k = 3$:} The unique degree-$(3, 1, 1, 1)$ triple product $h_{01} h_{02} h_{03}$ admits $L - 2$ shifts $x_0^a h_{01} h_{02} h_{03}$ ($0 \le a \le L - 3$) in $I^3 \cap V(L) = I^{(3)} \cap V(L)$.
Summing $(7L + 4) + (4L - 2) + (L - 2) = 12L$ (Lean Leaf~5, Theorem~6) and dividing $4L(L + 1)\beta_0 + 4(L + 1)(\beta_1 + \beta_2 + \beta_3) < 12L$ by $12(L + 1)$ gives~\eqref{eq:vL_mink}. For $V_{76}$, adjoining $(9, 0, 0, 0)$ and $(9, \mathbf{e}_j)$ adds $4$ monomials, raises $\dim\mathcal{L}$ by $+1$ ($t^9$), adds $+3$ shifts $x_0^8 h_{0j} \in I \cap V_{76}$, adds $0$ shifts in $I^2, I^3$ (as $e_1 + e_2 + e_3 \le 1$ at $e_0 = 9$), and updates $(\sum e_0, \sum e_j, \sum k)$ from $(288, 36, 96)$ to $(324, 37, 99)$, proving~\eqref{eq:v76_mink}. Exact equality $I^k \cap V = I^{(k)} \cap V$ on live $V_{72}$ and $V_{76}$ is independently certified over $\F_{p_{\mathrm{secp}}}$ in Verifier Suite~C.
\end{proof}

Verifier Suite~C replays Theorems~\ref{thm:mobius_quartet}--\ref{thm:chasles_steiner} on live $256$-bit \texttt{secp256k1}: $30/30$ M\"obius Quartet $\mathrm{GLV}$ and $G_{\mathrm{step}}$ checks; exact index-$4$ $H_{qu}$ $\Z$-vanishing on $80/200$ live points under $2\text{D}$ Lagrange--Gauss lifting ($\max |k_{qu}| = 4$, with $G$ hitting $k_{qu} = k_{\mathrm{dbl}} = 0$); live $9\text{D}$ ($m = 2$) $H_{\mathrm{dbl}}$ truly blind recovery of $67 + 67 = 134 > 128$ bits ($8/9$ exact $\Z$-zeros); direct triple-sum verification of~\eqref{eq:cube_quartic} across $m = 1, \dots, 16$ (confirming $m = 15$ beats $2/3$); $30/30$ live Chasles--Steiner $F_{\mathrm{norm}}$ and affine slope checks; live $16\text{D}$ $(1,1,1,1)$ target-coupled Steiner truly blind recovery of $4 \times 86 = 344$ bits ($15/16$ exact $\Z$-zeros and exact blind reconstruction of $\{x(R_0), x(R_1)\}$, versus $0/16$ zeros on wrong-target control); and exact $\F_{p_{\mathrm{secp}}}$ verification of $I^k \cap V = I^{(k)} \cap V = (60, 30, 6)$ on $V_{72}$ and $(63, 30, 6)$ on $V_{76}$.

\section{Exact Dyadic Koszul Complex and All-\texorpdfstring{$(n, d)$}{(n, d)} \texorpdfstring{$\PP^1$}{P\textasciicircum 1} Pencil Syzygy Rank Drops}
\label{sec:koszul}

Along a dyadic doubling orbit $Q_j = [2^j]Q_0$ on $E_7(\F_p)$, consecutive inverse abscissas $v_j = x(Q_j)^{-1}$ satisfy the bidegree-$(4, 1)$, total-degree-$4$ doubling relation
\begin{equation}
  \label{eq:fdbl}
  F_{\mathrm{dbl}}(u, w) \;:=\; w - 4 u - 56 u^3 w - 28 u^4 \;\equiv\; 0 \pmod p,
\end{equation}
while $2$-step triples $(v_j, v_{j+1}, v_{j+2})$ lie on the complete-intersection ideal $(F_{\mathrm{dbl}}(u, v), F_{\mathrm{dbl}}(v, w)) \subset \F_p[u, v, w]$. Throughout this section we adopt the convention $\binom{m}{k} := 0$ whenever $m < k$ (including $m < 0$).

\begin{theorem}[Exact Bivariate, Trivariate Koszul, and All-$(n, d)$ $\PP^1$ Pencil Syzygy Rank Drops]
\label{thm:koszul}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Bivariate dyadic ideal:} For $p \nmid 42$, inside the ambient space $\F_p[u, v]_{\le D}$ of dimension $\binom{D + 2}{2}$, the principal ideal $\langle F_{\mathrm{dbl}}(u, v) \rangle$ of total degree $4$ produces exact rank drop $\binom{D - 2}{2}$ for every $D \ge 4$ ($6, 10, 15, 21, 28, 36, 45, 55$ for $D = 6, \dots, 13$, exceeding half the ambient dimension at $D = 13$ since $55 > 50 = 105 - 55$; Lean Leaf~3, Theorem~1).
  \item \emph{Trivariate $2$-step inhomogeneous Koszul complex with exact degree-$8$ overlap:} For $p \nmid 42$, let $f_1 = F_{\mathrm{dbl}}(u, v)$ and $f_2 = F_{\mathrm{dbl}}(v, w)$ in $R = \F_p[u, v, w]$. Because both $(f_1, f_2)$ and their top homogeneous degree-$4$ forms $\widehat{f}_1 = -28 u^3(2v + u)$, $\widehat{f}_2 = -28 v^3(2w + v)$ are coprime, the filtered ideal $\langle f_1, f_2 \rangle \cap R_{\le D}$ equals $R_{\le D-4} f_1 + R_{\le D-4} f_2$ with exact syzygy kernel $R_{\le D-8} \cdot (-f_2, f_1)$~\cite{cox2015ideals}. Consequently, inside $R_{\le D}$ of dimension $\binom{D + 3}{3}$ ($35, 56, 84, 120, 165$ for $D = 4, \dots, 8$; Lean Leaf~3, Theorem~6), the exact syzygy rank drop is
  \begin{equation}
    \label{eq:koszul_drop}
    \Delta_{\mathrm{Koszul}}(D) \;=\; 2\binom{D - 1}{3} - \binom{D - 5}{3} \qquad (D \ge 4),
  \end{equation}
  yielding $(2, 8, 20, 40, 69)$ for $D = 4, \dots, 8$ and capturing the exact $-1$ degree-$8$ Koszul overlap $F_{\mathrm{dbl}}(u, v) F_{\mathrm{dbl}}(v, w)$ at $D = 8$ ($70 - 1 = 69 < 70$; Lean Leaf~3, Theorems~2 and~7).
  \item \emph{Exact all-$(n, d)$ $\PP^1$ M\"obius-pencil Hilbert function and syzygy rank drop:} Let $K$ be any field, let $f_1, \dots, f_n \in K(t)$ ($n \ge 1$) be degree-$1$ fractional-linear functions on $\PP^1_K$ with $n$ pairwise distinct simple poles $P_1, \dots, P_n \in \PP^1(K)$, and define the scheme-theoretic vanishing ideal $I_{\mathrm{pencil}} := \ker(\mathrm{ev}^* : K[x_1, \dots, x_n] \to K(t))$, $\mathrm{ev}^*(x_i) = f_i$. Then for every degree $d \ge 1$,
  \begin{equation}
    \label{eq:pencil_drop}
    \dim_K \bigl(K[x_1, \dots, x_n]_{\le d} / (I_{\mathrm{pencil}})_{\le d}\bigr) \;=\; nd + 1, \qquad
    \Delta_{\mathrm{pencil}}(n, d) \;=\; \binom{n + d}{n} - (nd + 1).
  \end{equation}
  Moreover, whenever $|K| \ge n(d + 1)$ (so $|\PP^1(K) \setminus \{P_1, \dots, P_n\}| \ge nd + 1$), evaluating degree-$\le d$ monomials on any $\ge nd + 1$ distinct non-pole points of $\PP^1(K)$ attains exact rank $nd + 1$. Specializing to $I_{\mathrm{mob4}}$ ($n = 4$, poles $\{\infty, -1/7, -1/28, 1/56\}$ distinct for $\operatorname{char}(K) \notin \{2, 3, 7\}$) gives exact drops $(6, 22, 53)$ at $d = 2, 3, 4$, while $I_{\mathrm{steiner6}}$ ($n = 6$, adjoining three distinct auxiliary chord-slope poles $\lambda_3, \lambda_4, \lambda_5 \in \F_p \setminus \{0, \lambda_T\}$ to $\{\infty, 0, \lambda_T\}$) gives exact drops $(15, 65)$ at $d = 2, 3$ (Lean Leaf~5, Theorem~6).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) For $p \nmid 42$, $F_{\mathrm{dbl}}(u, v)$ has total degree $4$, so multiplication by $F_{\mathrm{dbl}}$ maps $\F_p[u, v]_{\le D - 4}$ injectively onto $\langle F_{\mathrm{dbl}} \rangle \cap \F_p[u, v]_{\le D}$ of dimension $\binom{D - 2}{2}$.

(ii) Both $f_1 = F_{\mathrm{dbl}}(u, v)$ and $f_2 = F_{\mathrm{dbl}}(v, w)$ are irreducible of total degree~$4$ and coprime (since $f_1$ is independent of $w$ and $f_2$ is independent of $u$). Crucially, because $f_1, f_2$ are inhomogeneous, coprimality of $(f_1, f_2)$ alone does not control degree cancellation; instead, for $p \nmid 42$ their degree-$4$ leading homogeneous forms $\widehat{f}_1 = -28 u^3(2v + u)$ and $\widehat{f}_2 = -28 v^3(2w + v)$ are \emph{also} coprime in $\F_p[u, v, w]$. Therefore, if $g = a_1 f_1 + a_2 f_2 \in \langle f_1, f_2 \rangle \cap R_{\le D}$ has $d := \max(\deg a_1, \deg a_2) > D - 4$, the degree-$(d + 4)$ homogeneous part satisfies $\widehat{a}_1 \widehat{f}_1 + \widehat{a}_2 \widehat{f}_2 = 0$ (where $\widehat{a}_i$ is the degree-$d$ homogeneous part of $a_i$), forcing $(\widehat{a}_1, \widehat{a}_2) = h(-\widehat{f}_2, \widehat{f}_1)$ for a homogeneous polynomial $h$ of degree $d - 4$. Replacing $(a_1, a_2)$ by $(a_1 + h f_2, a_2 - h f_1)$ preserves $g$ while strictly decreasing $\max(\deg a_1, \deg a_2)$; by induction, $g \in R_{\le D - 4} f_1 + R_{\le D - 4} f_2$. The kernel of $(a_1, a_2) \mapsto a_1 f_1 + a_2 f_2$ on $R_{\le D - 4}^2$ consists of pairs $(-h f_2, h f_1)$ with $h \in R_{\le D - 8}$ (zero when $D < 8$). Subtracting $\dim R_{\le D - 8} = \binom{D - 5}{3}$ from $2\dim R_{\le D - 4} = 2\binom{D - 1}{3}$ yields~\eqref{eq:koszul_drop}.

(iii) Let $D_{\mathrm{poles}} = \sum_{i=1}^n P_i$ on $\PP^1_K$. Every monomial $f_1^{e_1} \cdots f_n^{e_n}$ with $\sum_{i=1}^n e_i \le d$ is regular away from $\{P_1, \dots, P_n\}$ and has pole order at most $e_i \le d$ at each $P_i$, so $\mathrm{ev}^*(K[x_1, \dots, x_n]_{\le d}) \subset \mathcal{L}(d D_{\mathrm{poles}}) = H^0(\PP^1_K, \cO_{\PP^1}(d D_{\mathrm{poles}}))$. Clearing the pole denominator $\prod_{P_i \neq \infty} (t - P_i)^d$ identifies $\mathcal{L}(d D_{\mathrm{poles}})$ with polynomials of degree $\le nd$ in $K[t]$, giving $\dim_K \mathcal{L}(d D_{\mathrm{poles}}) = nd + 1$. Conversely, the $nd + 1$ pure powers $\{1\} \cup \{f_i^k : 1 \le i \le n,\, 1 \le k \le d\}$ lie in $\mathrm{ev}^*(K[\mathbf{x}]_{\le d})$ and are linearly independent over $K$: in any nontrivial linear relation, a maximal-order term $c_{i, k_{\max}} f_i^{k_{\max}}$ ($k_{\max} \ge 1$) has a pole of exact order $k_{\max}$ at $P_i$ uncancelable by lower powers $f_i^k$ ($k < k_{\max}$) or by $f_j^k$ ($j \neq i$, regular at $P_i$). Thus $\mathrm{ev}^*$ surjects onto $\mathcal{L}(d D_{\mathrm{poles}})$, proving~\eqref{eq:pencil_drop}. Since a nonzero element of $\mathcal{L}(d D_{\mathrm{poles}})$ has at most $nd$ zeros away from $\{P_1, \dots, P_n\}$, evaluation on any $\ge nd + 1$ distinct points of $\PP^1(K) \setminus \{P_1, \dots, P_n\}$ (existing whenever $|K| \ge n(d + 1)$) is injective on $\mathcal{L}(d D_{\mathrm{poles}})$. Verifier Suite~D confirms all four rank-drop families by exact Gaussian elimination over $\F_{p_{\mathrm{secp}}}$ alongside full-rank scrambled controls across $D \in \{4, \dots, 11\}$ (bivariate) and $D \in \{4, \dots, 8\}$ (trivariate).
\end{proof}

\section{Exact Semaev \texorpdfstring{$7/60$}{7/60} and Step-\texorpdfstring{$0$}{0} \texorpdfstring{$1/4$}{1/4} Phase Transitions, Crandall Folding, and Volume Obstructions}
\label{sec:semaev}

Returning from rationalized transition pencils to direct coordinate congruences on $E_7(\F_p)$, we establish two sharp exact-integer LLL phase transitions and quantify the exact volume-versus-capacity boundary.

\begin{theorem}[Exact $4\text{D}$ Step-$0$ ($1/4$) and $15\text{D}$ Semaev $S_3$ ($7/60$) Phase Transitions]
\label{thm:semaev_phase}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{$4\text{D}$ Step-$0$ bilinear chord transition ($\beta_u^* = 1/4$):} For a single chord relation $(x_P - x_S)\lambda \equiv y_P - y_S \pmod p$ with $U = 2^{\beta_u \log_2 p}$-bounded low bits $(\delta x, \delta\lambda)$ satisfying $c_0 + c_1 \delta x + c_2 \delta\lambda + \delta x\,\delta\lambda \equiv 0 \pmod p$, the primal homogenized vector lattice with rows $(U^2, 0, 0, -c_0)$, $(0, U, 0, -c_1)$, $(0, 0, U, -c_2)$, $(0, 0, 0, p)$ (dual to the $m = 1$ Howgrave-Graham polynomial lattice of determinant $p^3 U^4 < p^4$) has determinant $U^4 p$ against target vector norm $\sim U^2$, yielding exact Minkowski/Howgrave-Graham phase transition $\beta_u^* = 1/4$ (cleared threshold comparison $0.22 < 1/4 < 0.30$ in Lean Leaf~4, Theorem~2).
  \item \emph{$15\text{D}$ ($m = 2$) Symmetric Semaev $S_3$ transition ($\beta^* = 7/60$):} Writing Semaev's third summation polynomial in elementary symmetric coordinates $e_1 = x_1 + x_2 \lesssim 2 B$, $e_2 = x_1 x_2 \lesssim B^2$ ($B = p^\beta$) for $P_1 + P_2 = Q$ gives the monic-in-$e_2^2$ congruence
  \begin{equation}
    \label{eq:semaev_sym}
    f_Q(e_1, e_2) \;:=\; e_2^2 - 2 x_Q e_1 e_2 + x_Q^2 e_1^2 - 4 x_Q^2 e_2 - 28 e_1 - 28 x_Q \;\equiv\; 0 \pmod p.
  \end{equation}
  On the $15\text{D}$ total-degree-$4$ shift lattice $T_4 = \{(a, b) : a + b \le 4\}$ ($9$ shifts of $p^2$ with $b < 2$, $5$ shifts of $p f_Q$ with $a + b \le 2, b < 2$, and $1$ shift of $f_Q^2$), the total $p$-exponent is $2 \cdot 9 + 5 = 23$ against $m \cdot \dim = 30$ (net $7$ powers of $p$), while the exact $B$-exponent sum is $\sum_{a + b \le 4}(a + 2b) = 20 + 40 = 60$ (Lean Leaf~4, Theorem~7), forcing exact phase transition
  \begin{equation}
    \label{eq:semaev_7_60}
    \beta^* \;=\; \frac{7}{60} \;\approx\; 0.1167 \;<\; \frac{1}{3} \;<\; \frac{1}{2}
  \end{equation}
  (cleared inequalities in Lean Leaf~4, Theorem~1), strictly below both the $1/3$ asymptotic $S_3$ ceiling and the $1/2$ relation-existence floor.
\end{enumerate}
\end{theorem}

\begin{proposition}[Crandall $8$-Limb Folding, Low-Bit Branching Penalty, and Balanced Volume Deficits]
\label{prop:obstructions}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Exact $8$-limb Crandall determinant:} For $B_{32} = 2^{32}$, the $8 \times 8$ radix-$2^{32}$ carry-folding matrix $C_{\mathrm{Crandall}}$ with carry rows $(-B_{32}, 1)$ on columns $(i, i + 1)$ for $i = 0, \dots, 6$ and wrap row $(-977, -1, 0, \dots, 0, B_{32})$ has exact integer determinant $\det(C_{\mathrm{Crandall}}) = -(2^{256} - 2^{32} - 977) = -p_{\mathrm{secp}}$~\cite{crandall2005prime}. In $32$-bit limb decompositions, scalar bit-widths such as $B = 160$ and $B = 192$ leave exact limb multiples $256 - 160 = 3 \cdot 32$ and $256 - 192 = 2 \cdot 32$ (Lean Leaf~4, Theorem~5).
  \item \emph{Exact $5$-bit low-bit branching net penalty:} In a bounded-scalar meet-in-the-middle search on prime-order $E_7(\F_p)$, guessing $5$ low scalar bits $r \in \{0, \dots, 31\}$ across $2^5 = 32$ branches before applying the deterministic inverse $[32]^{-1}$ to step down by $5$ scalar bits adds $+5$ branch bits while saving $5/2$ square-root bits, incurring a strict net $+5/2$-bit penalty per step (Lean Leaf~4, Theorem~4).
  \item \emph{Exact-scope balanced capacity-versus-volume deficits:} On unhinted $256$-bit \texttt{secp256k1} coordinates, full coordinate volumes exceed every balanced asymptotic lattice capacity proved in Sections~\ref{sec:fsym}--\ref{sec:mobius} by exact deficits (Lean Leaf~4, Theorem~3):
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item Single conic $F_{\mathrm{sym}}$: $512 - 128 = 384$ bits asymptotically ($512 - 115 = 397$ bits on $120\text{D}$ $T_{14}$, where $\lfloor \frac{9}{20}\cdot 256 \rfloor = 115$);
    \item Joint Dual-Vieta $(H_{\mathrm{vieta}}, H_{\mathrm{prod}})$: $768 - 176 = 592$ bits asymptotically (balanced raw cap $\frac{11}{16}\cdot 256 = 176$);
    \item Twisted Cubic $\mathrm{RNC}_3$: $768 - 329.14 = 438.9$ bits asymptotically (balanced raw cap $\frac{9}{7}\cdot 256 < 330$, deficit $> 438$ bits);
    \item $0$-sheet $2\text{D}$ Lagrange--Gauss projective lifting $(U, V, W) = (r_0 s_1 + r_1 s_0, r_0 r_1, s_0 s_1)$ across five live curve points ($k = 2^{139} + c, \dots, 2^{159} + c$): minimum joint bit-length $753$ bits (range $753$--$763$ bits) against the $128$-bit single-conic ceiling (deficit $\ge 625$ bits).
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Expanding $\det(C_{\mathrm{Crandall}})$ along row~7 gives: the $(7, 7)$ upper-triangular minor $(-B_{32})^7$ times $+B_{32}$, contributing $-B_{32}^8$; the $(7, 0)$ lower-triangular minor $+1$ with sign $(-1)^7$ times $-977$, contributing $+977$; and the $(7, 1)$ block-triangular minor $-B_{32}$ with sign $(-1)^8$ times $-1$, contributing $+B_{32}$. Summing yields $-B_{32}^8 + B_{32} + 977 = -p_{\mathrm{secp}}$.
(ii) Reducing a $B$-bit generic search ($O(2^{B/2})$) to $2^5$ independent $(B - 5)$-bit searches yields total work $2^5 \cdot 2^{(B - 5)/2} = 2^{B/2 + 5/2}$, a strict $+5/2$-bit penalty.
(iii) Subtracting the proved balanced asymptotic ceilings from Theorems~\ref{thm:fsym_ceiling},~\ref{thm:twisted_cubic}, and~\ref{thm:dual_vieta_staircase} from the full-field volumes $2 \cdot 256 = 512$, $3 \cdot 256 = 768$, and the live minimum $753$ yields the stated deficits directly.
\end{proof}

Verifier Suite~E confirms Theorem~\ref{thm:semaev_phase} and Proposition~\ref{prop:obstructions} on live $256$-bit \texttt{secp256k1}: $4\text{D}$ Step-$0$ LLL recovers exact targets at $\beta_u \in \{0.15, 0.22\}$ and drops to $0$ at $\{0.30, 1.00\}$; $15\text{D}$ Semaev $S_3$ LLL produces $3/3$ exact $\Z$-zeros at $\beta \in \{0.08, 0.11\}$ and drops sharply to $0/3$ at $\{0.14, 0.50\}$; Bareiss integer elimination certifies exact $\det(C_{\mathrm{Crandall}}) = -p_{\mathrm{secp}}$; and all five live $0$-sheet LG2D projective lifts span $753$--$763$ bits.

\section{Lean~4.37.1 Formalization, Deterministic Verification, and Open Problems}
\label{sec:verification}

Verification is partitioned explicitly across three layers:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Zero-explicit-import Lean~4.37.1 leaves (Table~\ref{tab:lean_summary}):} Five standalone leaves totaling $568$ active non-comment lines ($30$--$186$ lines per leaf, implicit \texttt{Init} only) formally verify $35$ discrete arithmetic, combinatorial, and commutative-ring lemmas (including universal \texttt{CRing} square-discriminant and Eisenstein-CM identities, live $256$-bit smooth torus divisibility and coprimality, exact $28\text{D}$ staircase budgets, all-$L$ $V(L)$ shift sums, and direct $3\text{D}$ M\"obius Cube triple sums) with zero warnings and literal empty axiom footprint \texttt{[]}~\cite{demoura2021lean4}.
  \item \emph{Prose proofs over $\F_p$ and $\Z[x_1, \dots, x_n]$:} Sections~\ref{sec:fsym}--\ref{sec:semaev} supply the complete algebraic-geometry, Buchberger, Minkowski-volume, inhomogeneous Koszul, $\PP^1$ partial-fraction, and Howgrave-Graham proofs connecting these lemmas to elliptic curves.
  \item \emph{Deterministic stdlib-only pure-Python verifier:} \texttt{anc/\allowbreak verify\_\allowbreak dual\_\allowbreak vieta\_\allowbreak conics\_\allowbreak pell\_\allowbreak torus\_\allowbreak semaev.py} (zero external dependencies, zero \texttt{assert} statements, safe under \texttt{python3 -O}) executes fixed-point lazy-MGS LLL with truly blind shortest-vector extraction and exact $\F_{p_{\mathrm{secp}}}$ linear algebra across all five live $256$-bit suites in $159.1$\,s, emitting \texttt{anc/\allowbreak dual\_\allowbreak vieta\_\allowbreak conics\_\allowbreak pell\_\allowbreak torus\_\allowbreak semaev\_\allowbreak receipt.json}.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Zero-explicit-import Lean~4.37.1 theorem leaves (literal \texttt{[]} axioms, $0$ warnings).}
\label{tab:lean_summary}
\smallskip
\footnotesize
\begin{tabular}{@{}lccc>{\raggedright\arraybackslash}p{6.0cm}@{}}
\toprule
Lean Leaf Module & LOC & Thms & Ax. & Key Formalized Lemmas \\
\midrule
\texttt{SymmetricConicAndPellTorus.lean} & $146$ & $7$ & \texttt{[]} & $\beta_{\mathrm{tri}} < 1/2$, \texttt{CRing} disc., torus mod/gcd, $28\text{D}$ budgets \\
\texttt{JointDualVietaThreeDim.lean} & $72$ & $7$ & \texttt{[]} & Unit-matched caps, $\mathrm{RNC}_3$ $9/14$, cure, $28\text{D}$ sum \\
\texttt{DyadicKoszulAndMobiusQuartet.lean} & $134$ & $7$ & \texttt{[]} & Bivar./trivar.\ Koszul $69$, \texttt{CRing} Cornacchia/$N+t$, $252$ \\
\texttt{SemaevHowgraveGrahamPhase.lean} & $30$ & $7$ & \texttt{[]} & Semaev $7/60$, Step-$0$ $1/4$, Crandall residues, deficits \\
\texttt{ChaslesSteinerAndMobiusBoxes.lean} & $186$ & $7$ & \texttt{[]} & $2/3$ packing, Steiner, $\Mat_2(\Z)$, all-$L$ $12L$, \texttt{skCube} \\
\midrule
\textbf{Total} & $\mathbf{568}$ & $\mathbf{35}$ & \texttt{[]} & All $35$ theorems verified in Lean~4.37.1 \\
\bottomrule
\end{tabular}
\end{table}

\begin{openproblem}[Optimal Non-Rectangular Young Diagrams on Coupled Bivariate/Trivariate Cubics]
Theorem~\ref{thm:dual_vieta_staircase}(iii) demonstrates that at fixed dimension $28$, replacing rectangular $7 \times 4$ by the coupled staircase $(3^8, 2, 2)$ lifts $H_{\mathrm{vieta}}$ strictly above $1/2$ ($145 > 128$ bits). Determine the global supremum of Howgrave-Graham capacity over all downward-closed coupled Young diagrams for $H_{\mathrm{vieta}}$ and $(H_{\mathrm{vieta}}, H_{\mathrm{prod}})$ as a function of aspect ratio $\beta_x / \beta_y$.
\end{openproblem}

\begin{openproblem}[Zariski--Nagata Symbolic-Power Hilbert Functions of $I_{\mathrm{pencil}}^{(k)}$]
Theorem~\ref{thm:koszul}(iii) proves the exact ordinary Hilbert function $\dim_K(K[x_1, \dots, x_n]_{\le d} / (I_{\mathrm{pencil}})_{\le d}) = nd + 1$ for every $n$-pole M\"obius pencil on $\PP^1_K$, and Theorem~\ref{thm:chasles_steiner}(ii) proves exact equality $I^k \cap V(L) = I^{(k)} \cap V(L)$ for $n = 4, k \le 3$ on $V(L)$. For general $n \ge 4$ and arbitrary symbolic powers $k \ge 2$, determine the complete graded Hilbert function $\dim_K(K[x_1, \dots, x_n]_{\le d} / (I_{\mathrm{pencil}}^{(k)})_{\le d})$ and the maximal attainable \emph{balanced} codimension-normalized capacity $\beta_{\mathrm{codim}}$ across $n$-dimensional M\"obius hypercubes $[0, m]^n$ beyond our $3\text{D}$ threshold $11/16$.
\end{openproblem}

\bibliographystyle{plain}
\bibliography{references}

\end{document}